\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=26mm,bottom=26mm,headheight=14pt,headsep=13pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathpazo,courier,microtype,booktabs,tikz,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{HTML}{123445}
\definecolor{sea}{HTML}{006660}
\definecolor{rust}{HTML}{A33F19}
\hypersetup{colorlinks=true,urlcolor=sea,citecolor=sea,linkcolor=sea,
 pdfauthor={Gabriel Arellano}, pdftitle={Vertex denominators beyond golden parallelograms and twisted Fibonacci spirals}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newcommand{\floor}[1]{\lfloor #1\rfloor}

\newcommand{\DOI}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\tri}{\mathcal{T}}
\newcommand{\sem}{\mathcal{S}}
\newcommand{\rid}{\mathcal{D}}
\newcommand{\tagline}[1]{\par\noindent\textbf{\color{sea}#1}\quad}
\begin{document}
\thispagestyle{empty}
\begin{center}
{\LARGE\bfseries\color{ink} Vertex denominators beyond golden\\[4pt]
parallelograms and twisted Fibonacci spirals}\\[10pt]
\href{https://hexagonmath.org/users/user_5d57b546-f940-4c95-9864-6075310e706d}{Gabriel Arellano}\enspace$\cdot$\enspace 1 January 2027
\end{center}
\begin{abstract}
Chaiken, Hanusa and Zaslavsky conjectured that certain Fibonacci configurations attain the largest vertex denominator in rider arrangements on the unit square. We give counterexamples to their Conjectures 5.5, 5.8, 5.10 and 6.7. Repeated bisection produces trident vertices of denominator $2^r$ on $2r+1$ and $2r+2$ labels. These exceed the proposed values for every odd $q\ge7$ and every even $q\ge10$. Semiqueen vertices on ten and twelve labels have denominators 9 and 14. For a rider with four moves, a four-point boundary path has denominator 8, whereas all 24 orders of the twisted Fibonacci spiral give at most 7. A single bound on the coordinate span handles all choices of boundary fixations.
\end{abstract}

\section{The four comparisons}
A rider moves along a finite set of directions represented by pairwise nonparallel primitive integer vectors. Put $q$ labelled copies on the closed unit square. For each direction $(a,b)$ the attack equation for labels $i\ne j$ is
\[
 b(x_i-x_j)=a(y_i-y_j).
\]
Fixations set one coordinate equal to zero or one. At a \emph{vertex}, the attack equations and fixations that hold have a unique simultaneous solution in $\mathbb R^{2q}$ \cite[\S2.1]{chz}. The coordinates are rational by linear elimination. Coincidences are allowed. The \emph{denominator} is the least positive integer multiplier making all coordinates integral \cite[Lemma~2.1]{chz}.

Let $\Delta_q(M)$ be the largest vertex denominator for directions $M$. Our three sets are
\[
 \tri=\{(0,1),(1,1),(-1,1)\},\qquad \sem=\{(1,0),(0,1),(-1,1)\},
\]
\vspace{-1.0em}
\[
 \rid=\{(1,0),(1,1),(2,1),(3,2)\}.
\]
Here $\tri$ is the trident and $\sem$ the semiqueen. In the following comparisons the third column bounds every vertex of the proposed form and the fourth is attained by a vertex of the same rider. The fourth column thus provides lower bounds for the respective maxima.

\begin{theorem}\label{four}
The following strict separations hold.
\begin{center}\small
\begin{tabular}{@{}lclcl@{}}
\toprule
Rider & $q$ & Upper bound for proposed family & Witness & Conjectures in \cite{chz}\\
\midrule
$\tri$ & 7 & Golden parallelograms $\le 7$ & 8 & 5.5, 5.10\\
$\sem$ & 10 & Golden parallelograms $\le 8$ & 9 & 5.5, 5.8\\
$\sem$ & 12 & Golden parallelograms $\le 13$ & 14 & 5.5, 5.8\\
$\rid$ & 4 & Twisted spirals $\le 7$ & 8 & 6.7\\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}

Conjectures 5.5 and 6.7 concern the form of a maximizer. Conjectures 5.8 and 5.10 give numerical values. We use $F_0=F_1=1$ and $F_{j+2}=F_{j+1}+F_j$ as in \cite[\S5.2]{chz}. The examples do not determine the true maxima or the periods of counting quasipolynomials.

\newpage
\section{Two ways to force a large denominator}
\subsection{Tridents by repeated bisection}

\begin{theorem}\label{bisect}
For each integer $r\ge1$ there are vertices of denominator $2^r$ for both $2r+1$ and $2r+2$ tridents. The odd case exceeds the value in Conjecture~5.10 of \cite{chz} for $r\ge3$, and the even case does so for $r\ge4$.
\end{theorem}

\begin{proof}
Anchor $O=(0,0)$ and $B_0=(1,0)$ by their fixations. For $1\le j\le r$, intersect the line $y=x$ through $O$ with the line of slope $-1$ through $B_{j-1}$. This forces
\[
 A_j=(2^{-j},2^{-j}).
\]
Drop vertically to the bottom edge to force $B_j=(2^{-j},0)$. Stop at $A_r$ for the odd case and at $B_r$ for the even case. Each step is uniquely determined by the two active equations used. All points are distinct, and the coordinate $2^{-r}$ forces the full denominator.

For $2r+1$ labels the prediction is $F_{r+2}-1$. At $r=3$ we have $F_5=8=2^3$. Since $F_{r+3}\le2F_{r+2}$, we obtain $F_{r+2}\le2^r$ for $r\ge3$. At $2r+2$ the prediction is $2F_{r+1}-1$, which is less than $2^r$ by the same estimate with $r-1$.
\end{proof}

\begin{center}
\begin{tikzpicture}[x=6.9mm,y=6.9mm,font=\small]
\draw[ink,thin] (0,0) rectangle (8,8);
\draw[sea,thick] (0,0)--(4,4);
\draw[sea,dashed] (4,4)--(8,8);
\draw[rust,thick] (8,0)--(4,4)--(4,0)--(2,2)--(2,0)--(1,1);
\draw[thin,dashed,rust] (1,1)--(1,0);
\foreach \x/\y/\s in {0/0/O,8/0/B_0,4/0/B_1,2/0/B_2}{
 \fill[ink] (\x,\y) circle(2.1pt) node[below=2pt] {$\s$};}
\foreach \x/\y/\s in {4/4/A_1,2/2/A_2,1/1/A_3}{
 \fill[ink] (\x,\y) circle(2.1pt) node[above left] {$\s$};}
\draw[rust,fill=white] (1,0) circle(2.1pt);
\node[ink] at (4,-1.55) {Bisection, $r=3$};
\begin{scope}[xshift=79mm]
\draw[ink,thin] (0,0) rectangle (8,8);
\draw[sea,thick] (0,0)--(8,4);
\draw[rust,thick] (8,4)--(2,0);
\draw[sea,thick] (2,0)--(8,3);
\foreach \x/\y/\s in {0/0/1,2/0/3}{
 \fill[ink] (\x,\y) circle(2.1pt) node[below=2pt] {$P_{\s}$};}
\foreach \x/\y/\s in {8/4/2,8/3/4}{
 \fill[ink] (\x,\y) circle(2.1pt) node[right=1pt] {$P_{\s}$};}
\node[ink] at (4,-1.55) {Boundary path for $\rid$};
\end{scope}
\end{tikzpicture}
\end{center}
\noindent\small\textbf{Figure 1.} Both squares use units of $1/8$. The open circle on the left is the optional eighth point. On the right each step ends at a boundary and uses one of two directions.\normalsize

\subsection{A four-move rider using two directions}\label{path}
For $\rid$ take the four points
\[
 (P_1,P_2,P_3,P_4)=\tfrac18\big((0,0),(8,4),(2,0),(8,3)\big).
\]
The lower left corner, then the right, bottom and right edges, together with successive slopes $1/2,2/3,1/2$, determine them in order. The last ordinate forces denominator 8. This is the corner-trajectory mechanism of Hanusa and Mahankali \cite[Theorem~5.11]{hm}. Adding the two available directions of slopes 0 and 1 preserves uniqueness.

\newpage
\section{Two semiqueen vertices}\label{semi}
For a semiqueen, attacks mean equality of $x$, of $y$, or of $x+y$. Divide the first two data rows of each table by the displayed denominator to recover the points. For the proof let $X_i$ denote the unknown abscissa at any position marked $i$ in the $x$ row. Define $Y_j$ in the same way. All occurrences of each symbol agree by horizontal or vertical attacks. The fixations give $X_0=Y_0=0$ and $Y_d=1$.

\subsection{Ten labels}
\begin{center}
\begin{tabular}{@{}c|rrrrrrrrrr@{}}
\toprule
$d=9$ & 1&2&3&4&5&6&7&8&9&10\\
\midrule
$x$ numerator &0&2&4&1&2&4&0&4&0&1\\
$y$ numerator &4&2&0&5&4&2&9&5&5&4\\
sum &4&4&4&6&6&6&9&9&5&5\\
\bottomrule
\end{tabular}
\end{center}
The groups of equal sums give
\begin{align*}
 Y_4&=X_2+Y_2=X_4, & Y_5&=X_1+Y_4,\\
 X_1+Y_5&=X_2+Y_4=X_4+Y_2, & 1&=X_4+Y_5 .
\end{align*}
Thus $Y_2=X_2$, $X_4=Y_4=2X_2$ and $X_2=2X_1$. Consequently $Y_5=5X_1$ and $1=9X_1$. These equations force every entry and the coordinate $X_1$ gives the exact denominator.

\subsection{Twelve labels}
\begin{center}
\begin{tabular}{@{}c|rrrrrrrrrrrr@{}}
\toprule
$d=14$ &1&2&3&4&5&6&7&8&9&10&11&12\\
\midrule
$x$ numerator &0&1&2&1&2&5&0&5&0&2&0&5\\
$y$ numerator &4&3&2&4&3&0&14&9&2&0&9&4\\
sum &4&4&4&5&5&5&14&14&2&2&9&9\\
\bottomrule
\end{tabular}
\end{center}
Now the equal sums give
\begin{align*}
 Y_2&=X_2,& Y_4&=X_1+Y_3=X_2+Y_2,\\
 X_5&=X_1+Y_4=X_2+Y_3,& Y_9&=X_5+Y_4,\qquad 1=X_5+Y_9 .
\end{align*}
Hence $Y_4=2X_2$ and $Y_3=2X_2-X_1$. Substituting these into the two expressions for $X_5$ gives $X_2=2X_1$. Then $X_5=5X_1$, $Y_9=9X_1$ and $1=14X_1$. Again all coordinates are forced and $X_1$ attains the claimed denominator.

\paragraph{Comparison.}
For even $q$, Conjecture~5.8 in \cite{chz} predicts $F_{q/2}$. The values $F_5=8$ and $F_6=13$ are exceeded by one. To address the geometric assertion in Conjecture~5.5 separately, we must bound every allowed image of the golden rectangle. We next give a way to do this without enumerating boundary fixations.

\newpage
\section{Bounding every placement of a shape}
For an integral array $U=(U_1,\ldots,U_q)$ let $\spn(U)$ be the larger of its horizontal and vertical spans. A copy of $U$ is an array $\lambda U_i+v$ with the same scalar $\lambda$ and translation $v$ for all labels. Negative and zero scales are allowed.

\begin{lemma}\label{span}
If a vertex on the unit square is a copy of $U$, its denominator is at most $\max\{1,\spn(U)\}$.
\end{lemma}
\begin{proof}
Both axes must have a fixation. Otherwise translation in the free coordinate preserves all active equations. If neither axis has fixations at both ends, collapse every point onto the single corner specified by the two fixed values. This solves every active equation. Uniqueness forces the collapsed configuration, with denominator one.

In the remaining case two coordinates on one axis differ by one. Their signed difference $K$ in $U$ satisfies $\lambda K=1$. Subtract a fixed coordinate on each axis in turn. Every coordinate then differs from zero or one by an integer multiple of $1/K$. Thus the denominator divides $|K|$, and $|K|\le\spn(U)$.
\end{proof}

Relabelling the points preserves the equations up to their indices. We may therefore index the points in whichever order specifies a candidate shape. The lemma does not require primitive differences or distinct points.

\subsection{The six golden parallelograms}
In Proposition~5.3 of \cite{chz} the first point is $Z_1=(1,0)$. For $i\ge2$ set $k=\floor{i/2}$. The four entries below give $Z_i$ in order of residues $i\bmod 4=0,1,2,3$,
\[
  (F_k,0),\quad (F_k,F_{k-1}),\quad (0,F_k),\quad (F_{k-1},F_k).
\]
Use the first $q$ points. By Proposition~5.1 of \cite{chz}, we can use the directed sides
\[
 \tri:\ (0,2),(-1,-1),(1,-1),\qquad
 \sem:\ (1,0),(0,-1),(-1,1).
\]
In each triple the vectors sum to zero and the multipliers of the primitive moves have greatest common divisor one. Since two directions are independent, this gives the primitive relation. For each ordered pair $A,B$ of different sides, map $(x,y)$ to $xA-yB$. The minus sign makes the third direction parallel to $A+B$, as required by \cite[\S5.2]{chz}. Reversing all signs only changes the common scale.

For clarity, the following bounds can be checked by taking the range of each of the two coordinates in each of the six images. For the trident at $q=7$ it suffices to bound the ranges of $x,y,x+y,2x+y,x+2y,x-y$ and their negatives. For example $2x+y$ runs from 1 to 7, and $x+2y$ from 1 to 8. For the semiqueen the ranges of $x,y,x+y$ suffice. At $q=10$ their lengths are $5,8,7$ and at $q=12$ they are $13,8,12$. Thus the spans are bounded by $7,8,13$, respectively. Lemma~\ref{span} gives the first three upper bounds in Theorem~\ref{four}.

\newpage
\section{The 24 twisted spirals}
Take the rider $\rid$ and four labels. Write $a,b,c,e$ for the four moves in any order. Under the definition preceding Example~6.6 in \cite{chz}, retain each required pair whose labels are in range. The directions are
\[
 12:b,\qquad 23:a,\qquad 34:b,\qquad 13:c,\qquad 14:e .
\]
All four directions occur already at $q=4$. We need an upper bound that applies regardless of the choice of three fixations and even in the presence of extra incidences.

Write $[u,v]$ for the determinant of two vectors. Form the integer array
\begin{equation}\label{tw}
 U_1=0,\quad U_2=[a,c][b,e]b,\quad
 U_3=[a,b][b,e]c,\quad U_4=[a,b][b,c]e .
\end{equation}
The three equations from label 1 hold by construction. The other two follow by taking determinants of $U_3-U_2$ with $a$ and $U_4-U_3$ with $b$. Since the moves are pairwise nonparallel, $U_2\ne0$. In any solution, translate the first point to zero and scale the array in \eqref{tw} to match the second point. The third is then fixed by the intersection of lines of directions $a,c$, and the fourth by directions $b,e$. This argument includes the zero scale. Thus every solution is a copy of \eqref{tw}.

\begin{center}
\begin{minipage}{0.87\linewidth}
\small
\textbf{Finite check.} Number the directions $(1,0),(1,1),(2,1),(3,2)$ from 1 to 4. In each row fix $b$ and read the other indices $(a,c,e)$ in lexicographic order. The entries give the spans of \eqref{tw}.
\begin{center}
\begin{tabular}{@{}c|rrrrrr@{}}
\toprule
$b$ & 1st & 2nd & 3rd & 4th & 5th & 6th\\
\midrule
1 & 4 & 4 & 5 & 4 & 5 & 4\\
2 & 3 & 3 & 4 & 3 & 4 & 3\\
3 & 3 & 4 & 5 & 4 & 5 & 3\\
4 & 7 & 6 & 4 & 6 & 4 & 7\\
\bottomrule
\end{tabular}
\end{center}
For each array take the maximum minus the minimum in each coordinate, then the larger of the two differences. This calculation involves only four integer points per entry.
\end{minipage}
\end{center}

Lemma~\ref{span} now gives denominator at most 7 for every twisted spiral. The boundary path in Section~\ref{path} has denominator 8. This proves Theorem~\ref{four}.\hfill$\square$

\paragraph{Related counterexamples for ordinary queens.}
Parker \cite{parker} gives, in particular, a nine-queen vertex of denominator $37>F_9=34$, and addresses Conjectures~6.1 and 6.5 of \cite{chz}. His example is also a natural starting point for comparison with all twisted orders. Our comparison uses a different rider, four labels and the five equations above. We make no claim of priority for the failure of Conjecture~6.7.

\newpage
\section*{Proof files and verification}

\tagline{Witnesses.}
The ancillary Lean files use integral numerator arrays $P$ with a common denominator $d$. In \texttt{Vertices.lean}, \texttt{IsVertex} checks the box, distinctness for the witnesses, exact denominator and uniqueness under all active equations. In particular every integer multiplier clears the coordinates exactly when it is divisible by $d$. The theorem \texttt{IsVertex.unitBoard} gives the normalized statement over a linearly ordered field. The file \texttt{Halving.lean} proves Theorem~\ref{bisect}'s construction, ordering the raised points by increasing abscissa and the bottom points by decreasing abscissa after the origin.

\tagline{Competitors.}
For an arbitrary vertex written $P/d$, uniqueness and exact denominator imply the weaker predicate \texttt{Candidate} by \texttt{candidate\_of\_unit}. This direction matters because competitors need not have distinct points. Integer rigidity says that any integral solution with upper fixation value $u$ becomes $uP$ after multiplication by $d$. The file \texttt{Scaling.lean} derives this from uniqueness on the unit board and proves Lemma~\ref{span} in integer form. The relation \texttt{Similar} clears the denominators of the scale and translation. For nonconstant integral arrays their rationality follows by taking one nonzero coordinate difference. For constant arrays a zero scale suffices.

\begingroup\raggedright\tagline{Final statements.}
The file \texttt{Patterns.lean} evaluates the six maps and the 24 orders. The four results in \texttt{Conclusion.lean} are \texttt{trident\_gap}, \texttt{semiqueen\_gap}, \texttt{semiqueen12\_gap} and \texttt{rider\_gap}. Two further declarations prove the Fibonacci comparisons of Theorem~\ref{bisect}. The infinite comparison concerns the numerical conjecture. The six-map comparisons here are finite.\par\endgroup

Run \texttt{python3 anc/verify.py} for independent rational rank and geometry tests. With Lean 4.28.0 and its bundled standard library on the path, run \texttt{python3 anc/rebuild.py} for a clean build, axiom report and kernel replay. The formal statements use the explicit vertex and pattern definitions above. Their interpretation against the references, historical claims and priority are outside Lean.

\section*{Contributions and AI use}
Gabriel Arellano directed the search for checkable counterexamples in the queens project, set the review and formal verification requirements and selected the publication route. OpenAI's ChatGPT and its computational agents developed the mathematics, searched the literature, wrote the paper and code, and performed the checks. Separate AI agents reconstructed the definitions from the published sources and read the elaborated Lean statements without the paper or proofs. No human has checked and understood any part of the mathematical contribution.

\begingroup\small\raggedright

\endgroup
\end{document}